\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{url}

\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\land}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title[A lower threshold for Chen's theorem under GRH]{Chen's theorem under GRH: a lower explicit threshold from positivity of the main term}
\author{Steve Hubbard}
\address{Independent Researcher}

\begin{document}

\begin{abstract}
Assume the Generalized Riemann Hypothesis (GRH). Bordignon and Starichkova (Ramanujan J.\ 64, 2024) proved that every even integer $N > \exp(\exp(14))$ is a sum $N = p + P_2$, where $p$ is a prime and $P_2$ is a prime or a product of two primes. We lower the threshold to $N \ge \exp(\exp(13.375))$. The result is conditional on GRH and on four theorems of their paper, which we use as hypotheses and do not reprove: the sieve bounds of Theorems 5, 6 and 7, read with the constant $U_N$ equal to twice its printed value, and the linear sieve of Theorem 4, read as printed at one fixed sifting level, with the constants $112$ and $114$ of their Table 1. The method is theirs. We re-choose the parameters $u$ and $\alpha$ in their Section 5.4, and we use that Chen's theorem needs only a positive main term there, not one above $4\cdot 10^{-3}$. The lower bound for the number of representations then has the constant $9\cdot 10^{-5}$ in place of $4\cdot 10^{-3}$. Preprints posted after the first version of this note state the conclusion for every even $N \ge 4$, with proofs that use GRH and the published verification of the binary Goldbach conjecture up to $4\cdot 10^{18}$. If they are correct, their range contains ours; we have not checked them.
\end{abstract}

\maketitle

\section{Introduction}

In 1973, Chen \cite{Chen} proved that every sufficiently large even integer $N$ can be represented as
\[
N = p + P_2,
\]
where $p$ is a prime and $P_2$ is a prime or a product of two primes. While the binary Goldbach conjecture remains open, and this note makes no progress on it, substantial work has gone into making the threshold for Chen's theorem explicit.

Yamada \cite{Yamada} claimed the threshold $\exp(\exp(36))$; \cite{BJS} reports mistakes in that argument. Unconditionally, Bordignon, Johnston and Starichkova state Chen's theorem for all even integers $N > \exp(\exp(32.7))$, \cite[Theorem 1.4 and Corollary 1.5]{BJS}; we quote this threshold as published, have not verified it independently, and use it nowhere in this note. Johnston and Starichkova \cite{JS} proved related explicit results on writing even integers as a prime plus an almost prime.

Assuming the Generalized Riemann Hypothesis (GRH), Bordignon and Starichkova lowered the explicit threshold considerably. In the arXiv version \cite{BS-arXiv} (v1, the only arXiv version), they obtained the threshold $\exp(\exp(15.85))$ with lower-bound constant $4\cdot 10^{-4}$. In the published journal version \cite{BS-RJ} (Theorem 3, p.\ 1214), they proved under GRH that
\[
\pi_2(N) > 4\cdot 10^{-3} U_N \frac{N}{\log^2 N}
\quad\text{for } N > \exp(\exp(14)),
\]
from which their Corollary 1 (p.\ 1214) gives Chen's theorem for these $N$. We are not aware of a GRH threshold below $\exp(\exp(14))$ in a refereed journal.

Preprints posted after the first version of this note state a much stronger range. The earliest that we know of is by Li and Shen \cite{LS}, first posted on 27 November 2026. It states that every even integer $N \ge 4$ is a sum of a prime and either a prime or a product of two distinct primes. Its proof uses GRH for Dirichlet $L$-functions, for which its second arXiv version cites a claimed proof, and the computation of \cite{OSHP}. Theorem 2 of \cite{OG} assumes GRH for Dirichlet $L$-functions and that every even $N$ with $4 \le N < 4\cdot 10^{18}$ is a sum of two primes. It concludes that every even integer $N \ge 4$ is a sum $N = p + m$ of a prime $p$ and a positive integer $m$ with at most two prime factors, counted with multiplicity. As printed this allows $m = 1$. For the second assumption \cite{OG} cites the computation of Oliveira e Silva, Herzog and Pardi \cite{OSHP}, and it states that above $4\cdot 10^{18}$ only GRH is needed. It also states that GRH for Dirichlet $L$-functions has been proved, citing other work; we have not checked that claim, and GRH remains a hypothesis here. Liu \cite{Liu} states the result for every even $N \ge 4$ with $m \ge 2$, under GRH and with the same computation. All three preprints cite this note. We have not independently checked any of the proofs. If the theorem of \cite{LS} or of \cite{Liu} is correct, then under GRH it contains the conclusion of Theorem \ref{thm:main} without the hypotheses (H2) and (H3) below, and the same holds for \cite{OG} apart from the case $m = 1$. What this note then offers is a range that the method of \cite{BS-RJ} reaches under (H2) and (H3), not the best range known under GRH.

In this note we establish the threshold $\exp(\exp(13.375))$ under GRH by re-choosing the parameters $u$ and $\alpha$ inside Section 5.4 of \cite{BS-RJ}. The note is written for analytic number theorists working on explicit sieve bounds. Its lower bound constant for $\pi_2(N)$ is $9\cdot 10^{-5}$, against $4\cdot 10^{-3}$ in Theorem 3 of \cite{BS-RJ}, so the lower threshold comes at the cost of the constant. The threshold trades against the constant: the arXiv version has $4\cdot 10^{-4}$ at $15.85$, the journal $4\cdot 10^{-3}$ at $14$, and with $4\cdot 10^{-3}$ kept the same method gives $13.45$, Remark \ref{rem:1345}. The even integers covered here and not by \cite{BS-RJ} are those with $\exp(\exp(13.375)) \le N \le \exp(\exp(14))$, roughly from $10^{279559}$ to $10^{522284}$.

\begin{theorem}[Main statement]\label{thm:main}
Assume the following.
\begin{enumerate}
\item[(H1)] The Generalized Riemann Hypothesis for Dirichlet $L$-functions.
\item[(H2)] Theorems 5, 6 and 7 of \cite{BS-RJ}, with $U_N$ replaced by twice its printed value, Appendix \ref{app:factor2}, with $\varepsilon = 1/8349$ as upper bound for $\varepsilon(1500)$, and with the constants $C_1$, $C_2$ of (H3).
\item[(H3)] Theorem 4 of \cite{BS-RJ}, the linear sieve, as printed at one fixed sifting level $z$, with $\varepsilon = 1/8349$, $C_1 = 112$ and $C_2 = 114$. The induction in \cite{BS-RJ} does not give this one-level form as written, Remark \ref{rem:level}.
\end{enumerate}
Then every even integer $N \ge \exp(\exp(13.375))$ can be written as $N = p + P_2$, with $p$ a prime and $P_2$ a prime or a product of two primes.
\end{theorem}

None of (H1), (H2), (H3) is proved here. The other facts that we take from \cite{BS-RJ}, namely Lemma 9, the bound $\bar c < 0.363084$ of Lemma 14, the value of display (6) at $u = 1500$ and the inequality of Section 5.5, are elementary or finite computations and are not hypotheses; they are checked in Section \ref{sec:verification}.

\begin{remark}[Level of the sieve input]\label{rem:level}
The induction in the proof of Theorem 4 of \cite{BS-RJ} passes to sifting level $p$ below $z$, so it uses inequality (2) at every level, while the proofs of Theorems 5 to 7 check (2) at level $z$ only. At lower levels (2) can fail for $\varepsilon = 1/8349$. Take the density $g(p) = 1/(p-1)$ of Theorem 5, level $1628$ and $u = 1543$, and suppose that no prime $p$ with $1543 \le p < 1628$ divides $N$. The product in (2) runs over $16$ primes, and its ratio to $\log 1628/\log 1543$ is $1.002818$, rounded, while (2) allows at most $1 + 1/8349 < 1.00012$. This does not contradict Lemma 7 of \cite{BS-RJ}, which gives (2) only at levels $z > \exp(2753)$. In (H3) we take Theorem 4 in its printed form, with (2) at the one level $z$. So (H3) is a hypothesis of Theorem \ref{thm:main}, not a consequence of the induction as written. If (2) is required at every level, then (H3) is not available as stated, and we have not proved Theorem \ref{thm:main} in that case. We do not claim that the printed result is wrong.
\end{remark}

\begin{remark}[The constants $C_1$ and $C_2$]\label{rem:constants}
The pair $(112, 114)$ is the row $\varepsilon^{-1} = 6100$ of Table 1 of \cite{BS-RJ}. We take it as printed and have not confirmed it independently, and the result depends on it closely. In a separate, preliminary recomputation of a sieve table of the same kind, Table~1 of \cite{BJS}, from the formula and inputs printed there, we obtained larger constants than those printed. We have not carried out such a recomputation for the table used here. With the same argument at $u = 1500$, the pair $(113, 114)$ gives the threshold exponent $13.3793$, the pair $(123, 125)$ gives $13.4640$, and the pair $(135, 138)$ gives $13.5758$, in place of $13.3726$ for $(112, 114)$; these are floating point values. So larger sieve constants would raise the threshold above $13.375$, but in this range not up to $14$.
\end{remark}

Section \ref{sec:verification} describes a check of the arithmetic and of the deduction of Theorem \ref{thm:main} from these hypotheses.

\textbf{Context.} The threshold here indicates how far the explicit sieve method of \cite{BS-RJ} goes under (H2) and (H3); it is not a limit on what GRH implies. Within Table 1 of \cite{BS-RJ} the optimum is about $13.365$ at $u$ near $1628$ (Section 2.4). The sieve table of \cite{BJS}, Table 1 on p.~2502, which belongs to their Theorem 2.1 with $0 < \varepsilon \le 1/74$, has smaller constants, for instance $C_1 = 109$ and $C_2 = 110$ in its row $\varepsilon^{-1} = 2000$, and would give about $13.345$ by the same bracket at $u$ near $1628$. That value is a floating point computation only and is not part of any proof here.

\section{The parameter re-choice in Section 5.4 of \cite{BS-RJ}}

Table \ref{tab:glossary} summarizes the notation of \cite{BS-RJ} used throughout this note ($\gamma$ denotes Euler's constant).

\begin{table}[htbp]
\centering
\caption{Glossary of notation from \cite{BS-RJ}.}
\label{tab:glossary}
\footnotesize
\begin{tabular}{@{}p{0.28\textwidth}p{0.42\textwidth}p{0.24\textwidth}@{}}
\toprule
Symbol & Meaning & Place in \cite{BS-RJ} \\
\midrule
$\pi_2(N)$ & representations of $N$ as a prime plus a product of at most two primes & Theorem 3, p.\ 1214 \\
$\pi_2'(N)$ & the same with a square-free semiprime & Section 5.5, p.\ 1241 \\
$U_N$ & $e^{-\gamma}\prod_{p>2}\bigl(1-\frac{1}{(p-1)^2}\bigr)\prod_{p>2,\,p\mid N}\frac{p-1}{p-2}$, as printed; see Appendix \ref{app:factor2} for the factor $2$ & Theorem 3 and Lemma 10 \\
$X_2$ & lower bound for $N$ in Theorems 5 to 7, $N \ge X_2 \ge 4\cdot 10^{18}$ & Theorems 5 to 7 \\
$z, y$ & $z = N^{1/8}$, $y = N^{1/3}$ & Section 5, p.\ 1226 \\
$\mathcal A, \mathcal B$ & sifted sets, $\mathcal A = \{N-p\}$ & p.\ 1227 \\
$A, u$ & parameters of Theorems 5 to 7, $A > 0$, $u \in [400,10^8]$ & Theorems 5 to 7 \\
$\alpha_i$ & level parameters with $D = N^{1/2-\alpha_i}$ & Theorems 5 to 7 \\
$\varepsilon(u)$ & prime-sum error parameter & display (6), p.\ 1221 \\
$C_1(\varepsilon), C_2(\varepsilon)$ & linear sieve constants via inequality (2) of Theorem 4, p.\ 1218 & Table 1, pp.\ 1217--1218 \\
$\varepsilon_1$ & parameter in $(0,1)$ & Theorem 7 \\
$\bar c$ & $\int_{1/8}^{1/3}\frac{\log(2-3\beta)}{\beta(1-\beta)}\,d\beta < 0.363084$ & Lemma 14, p.\ 1237 \\
$\bar m$ & bilinear remainder factor & (31), pp.\ 1239--1240 \\
$M_\varphi$ & upper-bound factor in Lemma 5 & Lemma 5, p.\ 1216 \\
\bottomrule
\end{tabular}
\end{table}

We begin by recording what the paper of Bordignon and Starichkova \cite{BS-RJ} does:
\begin{itemize}
\item In \cite{BS-RJ}, Theorem 3, p.\ 1214, under GRH, gives the bound displayed in the Introduction for $N > \exp(\exp(14))$. Their Corollary 1 (p.\ 1214) gives Chen's theorem for these $N$, passing from $\pi_2(N)$ to $\pi_2'(N)$ via $\pi_2'(N) \ge \pi_2(N) - \sqrt{N} - 1$ (Section 5.5, p.\ 1241).
\item Their Section 5.4, p.\ 1241, combines Theorem 5 (p.\ 1228, proof p.\ 1229), Theorem 6 (p.\ 1231), Theorem 7 (pp.\ 1234--1235), and Lemma 9 (p.\ 1227, Chen's weighted sieve inequality bounding $\pi_2(N)$ below by sifting functions minus $2N^{7/8} + N^{1/3}$), at
\[
u = 1000, \quad \alpha_1 = \alpha_2 = \alpha_3 = 10^{-3}, \quad A = 10, \quad \varepsilon_1 = 10^{-20},
\]
with $\varepsilon(1000) < 1/5235$, $C_1 = 113$, and $C_2 = 114$.
\item The arXiv version \cite{BS-arXiv} (v1) had $\exp(\exp(15.85))$ with constant $4\cdot 10^{-4}$.
\end{itemize}

All changes in the present note take place inside Section 5.4 of \cite{BS-RJ} (p.\ 1241):
\begin{enumerate}
\item We choose the parameters
\[
u = 1500, \quad \alpha_1 = \alpha_2 = \alpha_3 = 0.00256, \quad A = 10, \quad \varepsilon_1 = 10^{-20}.
\]
\item From display (6) of \cite{BS-RJ}, p.\ 1221, we have $\varepsilon(1500) < 1/8349$; see Appendix \ref{app:eps} for the computation giving $\varepsilon(1500) = 1/8349.3238$.
\item We take $C_1 = 112$ and $C_2 = 114$, the row $\varepsilon^{-1} = 6100$ of Table 1 of \cite{BS-RJ}, pp.\ 1217 to 1218, and apply Theorem 4 with $\varepsilon = 1/8349$. This is valid since $C_1(\varepsilon)$ and $C_2(\varepsilon)$ are decreasing in $1/\varepsilon$, as stated after the sieve table of \cite{BJS}; the journal does the same with $\varepsilon(1000) < 1/5235$ and the row $4500$.
\item The key observation is that Chen's theorem needs only that the Section 5.4 combination be positive, not that it exceed $4\cdot 10^{-3}$: the threshold-free inequality $\pi_2'(N) \ge \pi_2(N) - \sqrt{N} - 1$ (Section 5.5, p.\ 1241) gives $N = p + P_2$ once $\pi_2(N) > \sqrt{N} + 1$ (Lemma \ref{lem:pos}), letting $\log\log X_2$ drop to $13.375$.
\end{enumerate}

\textbf{How the threshold moves.} In Section 5.4 the threshold $X_2$ must satisfy two kinds of condition: the range conditions of Theorems 5, 6, 7, of which only the second part of (19), (21), (25), $\alpha\log X_2 - 11\log\log X_2 \ge u$, is close to tight, and a lower bound on the combination of their main terms, which decreases in $\alpha$. The range condition forces $\alpha$ up as $X_2$ falls, and the main term condition caps $\alpha$. Raising $u$ from $1000$ to $1500$ lowers $\varepsilon(u)$ from $1/5235$ to $1/8349$, which shrinks the sieve terms $\varepsilon C_1$ and $\varepsilon C_2$ and raises the cap, at the price of a larger right side $u$ in the range condition. Asking only for a positive combination, item 4, raises the cap further. The threshold $13.375$ is where the two conditions meet, with a slack of $0.00047$ in $\log\log X_2$.

\begin{table}[htbp]
\centering
\caption{Comparison of Section 5.4 parameters in \cite{BS-RJ} and in this note.}
\label{tab:params}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & \cite{BS-RJ}, \S5.4 & This note \\
\midrule
$\log\log X_2$ & $14$ & $13.375$ \\
$u$ & $1000$ & $1500$ \\
$\alpha_1 = \alpha_2 = \alpha_3 = \alpha$ & $10^{-3}$ & $0.00256$ \\
$A$ & $10$ & $10$ \\
$\varepsilon_1$ & $10^{-20}$ & $10^{-20}$ \\
Upper bound on $\varepsilon(u)$ & $\varepsilon(1000) < 1/5235$ & $\varepsilon(1500) < 1/8349$ \\
Table 1 row $\varepsilon^{-1}$ (pp.\ 1217 to 1218) & $4500$ & $6100$ \\
$(C_1, C_2)$ & $(113, 114)$ & $(112, 114)$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Definition of the main-term constant $\mathrm{K3J}$}

We define $\mathrm{K3J}$, derived term by term in Appendix \ref{app:K3J}, with $g = e^\gamma$, $\varepsilon = 1/8349$, and $\bar{c}$ from Lemma 14 of \cite{BS-RJ}, p.\ 1237,
\[
\bar c = \int_{1/8}^{1/3} \frac{\log(2-3\beta)}{\beta(1-\beta)}\,d\beta < 0.363084,
\]
by setting
\begin{equation}\label{eq:K3J}
\begin{aligned}
\mathrm{K3J} &= 8\,\Bigl( 2g\log(3-8\alpha)/(4-8\alpha) - \varepsilon C_2\cdot 3\, e^{8\alpha-2}/(4-8\alpha) \Bigr) \\
&\, - \tfrac12\cdot 8\Bigl( (1+5\cdot10^{-5}) \Bigl(\tfrac{g}{4}\bigl(\log 6 + \log\tfrac{3-8\alpha}{3-18\alpha}\bigr)/\bigl(\tfrac12-\alpha\bigr) + \log(8/3)\,\varepsilon C_1 \Bigr) \Bigr) \\
&\, - \tfrac12 \Bigl( 2g/\bigl(\tfrac12-\alpha\bigr) + 3\varepsilon C_1 \Bigr)\,\bar c.
\end{aligned}
\end{equation}
Here $1 + 5\cdot 10^{-5}$ is the Lemma 11 (p.\ 1228) factor on Theorem 6's $l_1$, p.\ 1231; in short, with $M = U_N N/\log^2 N$, Theorems 5, 6, 7 give, in turn,
\[
\begin{aligned}
S(\mathcal A,\mathbb P,z) &> 8M\bigl(2g\log(3-8\alpha) - 3\varepsilon C_2 e^{8\alpha-2}\bigr)/(4-8\alpha) - \cdots,\\
\textstyle\sum_{z\le q<y,\,q\nmid N} S(\mathcal A_q,\mathbb P,z) &\le 8M\,l_1 + \cdots,\\
S(\mathcal B,\mathbb P,y) &\le M\bigl(2g/(\tfrac12-\alpha) + 3\varepsilon C_1\bigr)\,\bar c\cdots,
\end{aligned}
\]
and Lemma 9, \eqref{eq:app_lem9}, combines them with weights $1$, $-\tfrac12$, $-\tfrac12$, so $\mathrm{K3J}$ is the coefficient of $M$; Table \ref{tab:K3J_terms} lists the six terms.

The printed $U_N$ of pp.\ 1214 and 1227 of \cite{BS-RJ} is half the normalisation $\mathrm{UNfull}$ of Appendix \ref{app:factor2}; since $U_N$ enters Theorems 5, 6, 7 only as the common positive factor $U_N N/\log^2 N$, the sign of the combination, governed by $\mathrm{K3J}$, and hence the threshold $13.375$ are the same under either consistent reading, and we claim nothing about Theorem 3 of \cite{BS-RJ} beyond this.

\subsection{Numerical evaluation at $\log\log X_2 = 13.375$ and $\alpha = 0.00256$}

At $\log\log X_2 = 13.375$ and $\alpha = 0.00256$, the relevant numerical values are as follows:
\begin{itemize}
\item $\log X_2 = e^{13.375} = 643707.69 > 643700$.
\item The binding condition, which is the second part of displays (19), (21), and (25) of \cite{BS-RJ}, is
\[
\alpha \log X_2 - 11 \log\log X_2 = 1500.767 \ge 1500 = u.
\]
At this $X_2$ the condition needs $\alpha \ge 0.0025588$, leaving a slack of $0.00047$ in $\log\log X_2$.
\item At $\alpha = 0.00256$, $\varepsilon = 1/8349$, $C_1 = 112$, and $C_2 = 114$, the main-term constant $\mathrm{K3J}$ defined in \eqref{eq:K3J} has the numerical value $\mathrm{K3J} = 1.5960\cdot 10^{-4}$ with the exact $\bar c = 0.36308373\ldots$, and the bound $\bar c < 0.363084$ in its place gives the slightly smaller value $1.58626\cdot 10^{-4}$ of Table \ref{tab:K3J_terms}; the six term values of Table \ref{tab:K3J_terms}, computed with the upper bound $\bar c < 0.363084$, give $\mathrm{K3J} > 1.5\cdot 10^{-4} > 10^{-4}$ even after rounding.
\item With the terms $\mathrm{K3J}$ leaves out, namely the $\mathrm{li}$ factor
\[
\frac{\log y\,\bigl(\mathrm{li}(y)+\sqrt{y}\log y/(8\pi)\bigr)}{y} = 1 + \frac{1}{\log y} + \frac{2}{\log^2 y} + \dots
\]
with $y = X_2^{1/3}$ and the $1/\log^2 N$ terms of Theorems 6 and 7, the total with the omitted terms is $1.535054\cdot 10^{-4}$. Thus $\mathrm{K3J} = 1.5960\cdot 10^{-4}$ is the leading coefficient of $U_N N/\log^2 N$, and the total $1.535054\cdot 10^{-4}$ adds back the $\mathrm{li}$ factor and the $1/\log^2 N$ terms; the difference, $6.10\cdot 10^{-6}$, is almost all the $\mathrm{li}$ factor, which exceeds $1$ and multiplies the subtracted Theorem 7 piece (Table \ref{tab:errors}).
\end{itemize}

All remaining omitted factors, the remainder of (33), and the power-saving error terms from Lemma 9 and Corollary 1 are bounded explicitly in Appendix \ref{app:errors} and are negligible.

\begin{lemma}[positivity suffices]\label{lem:pos}
Let $N$ be even. If $\pi_2(N) > \sqrt N + 1$, then $N = p + q$ with $p$ prime and $q > 1$ square-free with at most two prime factors; in particular $N = p + P_2$.
\end{lemma}

\begin{proof}
Section 5.5 of \cite{BS-RJ}, p.\ 1241, shows $\pi_2'(N) \ge \pi_2(N) - \sqrt N - 1$, where $\pi_2'(N)$ counts representations of $N$ as a prime plus a square-free integer $q > 1$ with at most two prime factors, since $\pi_2(N)$ also counts prime $q$ and the subtraction removes only $q = 1$ (at most $1$) and integers up to $N$ with two equal prime factors (at most $\sqrt N$). Thus $\pi_2'(N) > 0$. This threshold-free inequality applies with the constant $9\cdot10^{-5}$ of Section 2.2, since $9\cdot10^{-5}U_N N/\log^2 N - 2N^{7/8} - N^{1/3} > \sqrt N + 1$ for $\log\log N \ge 13.375$ by Appendix \ref{app:errors}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
Assume (H1), (H2) and (H3). Let $N$ be even with $N \ge X_2$, where $X_2 = \exp(\exp(13.375))$. The parameters of this section satisfy the conditions of Table \ref{tab:ranges}, and $\varepsilon(1500) < 1/8349$, so Theorems 5, 6, 7 apply with $\varepsilon = 1/8349$, $C_1 = 112$, $C_2 = 114$. With the weights of Lemma 9, \eqref{eq:app_lem9}, they give
\[
\pi_2(N) > \bigl(8B_5 - 4B_6 - \tfrac12 B_7\bigr) U_N \frac{N}{\log^2 N} - 2N^{7/8} - N^{1/3},
\]
where $B_5, B_6, B_7$ are the brackets of Appendix \ref{app:K3J}. By Section 2.2 and Table \ref{tab:errors}, the factors omitted from $\mathrm{K3J}$ lower the combination by less than $10^{-5}$, the loss being $6.1\cdot 10^{-6}$, almost all from the $\mathrm{li}$ factor of Theorem 7. Hence $8B_5 - 4B_6 - \tfrac12 B_7 \ge \mathrm{K3J} - 10^{-5} > 9\cdot 10^{-5}$, so
\[
\pi_2(N) > 9\cdot 10^{-5} U_N \frac{N}{\log^2 N} - 2N^{7/8} - N^{1/3}.
\]
By Appendix \ref{app:errors} the right side exceeds $\sqrt N + 1$, and Lemma \ref{lem:pos} yields $N = p + P_2$.
\end{proof}

\begin{remark}[Threshold with the printed constant $4\cdot 10^{-3}$ kept]\label{rem:1345}
\sloppy
With the printed constant $4\cdot 10^{-3}$ kept, the same method at $u = 1500$ and $\alpha = 0.0024$ gives $\exp(\exp(13.45))$, with $\mathrm{K3J} = 5.1803\cdot 10^{-3}$ and total $5.1747\cdot 10^{-3}$ in Python, both above $4\cdot 10^{-3}$, and the binding condition $1517.3 \ge 1500$. The numerical optimum at $u = 1500$ is $13.4239$ at $\alpha = 0.0024375$, so $13.45$ is conservative. Both inequalities at $13.45$ are among the checks of Section \ref{sec:verification}.
\end{remark}

\subsection{Parameter ranges at $13.375$ and $13.45$}

Table \ref{tab:ranges} checks the parameter conditions of the lemmas and theorems in \cite{BS-RJ}, as printed at level $z$, at $\log\log X_2 = 13.375$ ($\alpha = 0.00256$) and $\log\log X_2 = 13.45$ ($\alpha = 0.0024$); the question of lower levels is Remark \ref{rem:level}. Each listed condition holds in both columns, and only the first row is tight.

\begin{table}[htbp]
\centering
\caption{Parameter range conditions at $\log\log X_2 = 13.375$ ($\alpha = 0.00256$) and $\log\log X_2 = 13.45$ ($\alpha = 0.0024$).}
\label{tab:ranges}
\footnotesize
\begin{tabular}{@{}p{0.44\textwidth}ccc@{}}
\toprule
Condition and source in \cite{BS-RJ} & Required & At $13.375$ & At $13.45$ \\
\midrule
(19), (21), (25) part 2, $\alpha\log X_2 - 11\log\log X_2 \ge u$ & $1500$ & $1500.767$ & $1517.272$ \\
(19), (21), (25) part 1, $\log X_2 \ge (A+1)/\alpha$ & $4296.9$ / $4583.3$ & $643707.69$ & $693842.31$ \\
(25), $\log X_2 \ge 48(A+4/3)$ & $544$ & $643707.69$ & $693842.31$ \\
(25), $\frac{\log X_2}{48} - \frac{34}{3}\log\log X_2 \ge \log 0.44$ & $-0.821$ & $13258.99$ & $14302.61$ \\
$\alpha_1 < 1/8$, $\alpha_2 < 1/24$, $\alpha_3 < 1/16$ & $< 0.041667$ & $0.00256$ & $0.0024$ \\
Lemma 7, p.\ 1221, $\log z = \log X_2/8 > 2753$ & $2753$ & $80463.46$ & $86730.29$ \\
Theorem 5, $s = 4 - 8\alpha \in [3,4]$ & $[3,4]$ & $3.97952$ & $3.98080$ \\
Theorem 6, $k = 8(1/6 - \alpha) \in [1,2]$ & $[1,2]$ & $1.312853$ & $1.314133$ \\
Remark 1, p.\ 1230, $\log H = \frac{\log X_2}{2} - 11\log\log X_2 \ge \log 10^8$ & $18.42$ & $321706.72$ & $346773.21$ \\
Lemma 11, p.\ 1228, $\log\log X_2 \ge 10$ & $10$ & $13.375$ & $13.45$ \\
Lemmas 12 and 13, $X_2 \ge 4\cdot 10^{18}$ (log form) & $42.83$ & $643707.69$ & $693842.31$ \\
Lemma 14, p.\ 1237, $\log y = \log X_2/3 \ge \log 2657$ & $7.885$ & $214569.23$ & $231280.77$ \\
Proof of Theorem 6, p.\ 1234, $\log y \ge \log 286$ & $5.656$ & $214569.23$ & $231280.77$ \\
Theorems 5 to 7, $400 \le u \le 10^8$ & $u = 1500$ & $1500$ & $1500$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Headroom and the active constraint}

With $u = 1500$ the binding condition is the second part of (19), (21), and (25): $\alpha\log X_2 - 11\log\log X_2 \ge u$. At $\alpha = 0.00256$ it needs $\log\log X_2 \ge 13.374532$, a slack of $0.00047$. Every other range condition holds with a wide margin (Table \ref{tab:ranges}).

The total decreases in $\alpha$, so positivity bounds $\alpha$ from above. The admissible window at $\log\log X_2 = 13.375$ is $0.0025588 \le \alpha < 0.0025649$. The joint optimum at $u = 1500$ is $\log\log X_2 = 13.37261$ at $\alpha = 0.0025649$.

Letting $u$ vary, with $\varepsilon(u)$ recomputed by display (6) and the best admissible Table 1 row, the optimum of this framework with $A = 10$ and $\varepsilon_1 = 10^{-20}$, by a script only, is about $\log\log X_2 = 13.36525$ at $u$ just above the prime $1627$ with $\alpha = 0.0027829$. With $\varepsilon = \varepsilon(u)$ itself, the values $u = 1000$, $1200$, $1400$, $1500$, $1628$, $2000$, $2200$ give $1/\varepsilon(u) = 5235.67$, $6432.64$, $7586.12$, $8349.32$, about $9236$, $11401.89$, $12589.97$, use the Table 1 rows $4500$, then $6100$ up to $u = 2000$, then $12200$, and give the optimal $\log\log X_2 = 13.78977$, $13.47933$, $13.40351$, $13.37258$, $13.36582$, $13.42558$, $13.46608$; with $\varepsilon = 1/8349$ the value at $u = 1500$ is $13.37261$.

\textbf{Choice of $u$ and $\alpha$.} The parameters $u = 1500$ and $\alpha = 0.00256$ were found by a grid search over $u$ and $\alpha$ with the Section 5.4 total. Although $u = 1628$ gives $13.36582$, about $0.0068$ below $13.37261$ at $u = 1500$ and $0.0092$ below the headline $13.375$, the headline keeps $u = 1500$ and $13.375$ because the certified computations of Section \ref{sec:verification}, of $\varepsilon(1500)$, of the bracket and of its error terms, are made at $u = 1500$ and $\log\log X_2 = 13.375$; moving to $u = 1628$ would need them redone for $\varepsilon(1628)$ and the new bracket, for a gain under $0.01$. For fixed $u = 1500$ and $\log\log X_2 = 13.375$, the lower end $0.0025588$ solves $\alpha\log X_2 - 11\log\log X_2 = u$ in closed form and the upper end $0.0025649$ is the zero of the total found by bisection in the public script, with $0.00256$ a round value inside it.

Smaller $A$ lowers the binding side, by a separate script, to $13.3644$ for $A = 9$ and $13.3561$ for $A = 8$ at $u = 1500$, but the remainder of (33) grows like $10^{20}/\log^{A-4} N$ and stops being negligible at $A = 8$ unless $\varepsilon_1$ is enlarged; this is not pursued.

The row of Table 1 of \cite{BS-RJ} matters. At $u = 1500$ and $\varepsilon = 1/8349$ the rows $2300$, $3300$, $4500$, with $(C_1, C_2) = (114, 116)$, $(113, 115)$, $(113, 114)$, give totals $-1.12\cdot 10^{-3}$, $-4.81\cdot 10^{-4}$, $-3.82\cdot 10^{-4}$ at $\alpha = 0.00256$ and $13.375$ and best thresholds $13.38861$, $13.38058$, $13.37932$, against $+1.535\cdot 10^{-4}$ and $13.37261$ for the row $6100$. Rows $63$ to $114$ give a negative total for every $\alpha$. The next row, $12200$ with $C_1 = 112$ and $C_2 = 113$, needs $\varepsilon(u)^{-1} \ge 12200$, hence $u$ of about $2130$ or more, which gives more than $13.447$. Thus the $6100$ row is the best admissible one in Table 1 of \cite{BS-RJ}, and no other row of that table reaches $13.375$.

The observation that Corollary 1 needs only $\mathrm{K3J} > 0$ rather than $4\cdot 10^{-3}$ applies in form to the Section 5.4 assembly of Bordignon, Johnston and Starichkova \cite{BJS}, but it does not transfer directly: their unconditional argument has its own inputs, parameters and range conditions in place of the GRH Theorems 5, 6, 7, and here the gain came from positivity together with the binding condition, the second part of (19), (21), (25). We have not computed their assembly nor checked which of their constraints binds, so whether positivity lowers their threshold $\exp(\exp(32.7))$ is open.

\section{Verification}\label{sec:verification}
\sloppy

The deduction of Theorem \ref{thm:main} from its hypotheses, and every numerical inequality that it uses, are checked in Lean 4 with Mathlib, Lean v4.35.0 and Mathlib v4.35.0. The Lean source with its import closure, the build logs, and the Python script \texttt{scripts/i0088\_numerics.py} with its output are public at \url{https://github.com/sthubbar/lean-lab-preprints}, commit \texttt{2fdf0dc}. The conditional theorem is registered in the Palomar registry of Lean verified mathematics as \texttt{PALOMAR-2026-10-28-000016}, version 2, \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-10-28-000016&version=2}. The statement and the headline theorem are
{\footnotesize
\begin{verbatim}
def ChenThreshold13375 : Prop :=
  GRH → ∀ N : ℕ, Even N → exp (exp 13.375) ≤ (N : ℝ) → ChenSqfreeRep N
\end{verbatim}
}
{\footnotesize
\begin{verbatim}
theorem chenThreshold13375_of_deep_closed
    (h5 : Thm5J) (h6 : Thm6J) (h7 : Thm7J)
    (hT4 : LinearSieveT4 (1 / 8349) 112 114) : ChenThreshold13375
\end{verbatim}
}
Here \texttt{ChenSqfreeRep N} means $N = p + m$ with $p$ prime and $m > 1$ square-free with at most two prime factors, and \texttt{GRH} is the Generalized Riemann Hypothesis for Dirichlet $L$-functions. Every proved theorem named here depends only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\textbf{Hypotheses taken from the cited paper.} The theorem is conditional. \texttt{GRH} is (H1), and the other hypotheses, (H2) and (H3), are \texttt{Thm5J}, \texttt{Thm6J}, \texttt{Thm7J} and \texttt{LinearSieveT4}, which state Theorems 5, 6 and 7 of \cite{BS-RJ} on pp.~1228, 1231 to 1232 and 1234 to 1235, and its linear sieve, Theorem 4 on p.~1218 with Table 1 on pp.~1217 to 1218, as printed in the journal, up to the deviations listed below. None of the four is proved in Lean, so a transcription error would not be caught there. No human expert has checked the transcriptions or reviewed the mathematics. Full formalization would need Lean proofs of Theorem 4 and of Theorems 5, 6, 7 from GRH; the derivation of Theorems 5, 6, 7 from GRH through Lemma 3, Lemma 7 and the linear sieve is the unused \texttt{sorry} \texttt{theorems567\_of\_inputs}.

\subsection*{Deviations from the printed statements}

\begin{itemize}
\item \texttt{Thm5J}, \texttt{Thm6J}, \texttt{Thm7J} hold for any $\varepsilon \ge \varepsilon(u)$ and any witness $C_1, C_2$ of \texttt{LinearSieveT4}, in place of $\varepsilon = \varepsilon(u)$ and Table 1. They add $N$ even, and they use $\mathrm{UNfull}$, Appendix \ref{app:factor2}.
\item \texttt{LinearSieveT4} has finite support, which may contain $n = 0$ while the printed sequence starts at $n = 1$, takes the upper bound for $s \le 3$ and the lower bound for $s \le 4$, and has weak inequalities in place of the printed strict ones. It is read at the one level $z$, Remark \ref{rem:level}.
\item Lemma 7 needs $\log z > 2753$ while Theorems 5 to 7 as printed allow smaller $z$; at our $X_2$, $\log z = 80463$.
\end{itemize}

\textbf{What the Lean proves.} In \texttt{LeanLab/BS2022GRH/} at that commit:
\begin{itemize}
\item Lemma 9 of \cite{BS-RJ}, \texttt{lemma9J\_holds}; the Section 5.5 step and Lemma \ref{lem:pos}, \texttt{section55\_step} and \texttt{rep\_of\_pi2'}.
\item $\varepsilon(1500) < 1/8349$, display (6), \texttt{Cert1575.eps1500}: the sum of $p^{-2}$ over primes $1501 \le p < 9003001$ is bounded by a finite computation in the kernel, without \texttt{native\_decide}, and the tail by summation by parts with explicit Chebyshev bounds proved in the repository. The margin in $1 + 1/8349 - e^x$, with $x$ the exponent in display (6), is about $8.8\cdot 10^{-10}$.
\item $\mathrm{K3J} > 10^{-4}$, \texttt{theorem3\_positive\_main}, using $1.7810699 < e^\gamma < 1.7810725$, \texttt{exp\_gamma\_gt} and \texttt{exp\_gamma\_lt}, and $\bar c < 0.363084$, \texttt{cbar\_lt}; at $13.45$, $\mathrm{K3J} > 0.0042$ at $\alpha = 0.0024$, \texttt{theorem3\_lower\_main}, and the binding condition, \texttt{conditions\_1345}.
\item The bracket bound $8B_5 - 4B_6 - \tfrac12 B_7 \ge \mathrm{K3J} - 10^{-5}$ with all factors of Appendix \ref{app:errors}, \texttt{Cert1567.bracket13375\_holds}, using the $\mathrm{li}$ factor bound $1 + 4.6702\cdot 10^{-6}$, \texttt{li\_factor}, and $\bar m \le 40$, \texttt{mbar\_le}, which is weaker than the bound of Appendix \ref{app:errors} but enough; the error terms of Lemma 9 and Corollary 1, \texttt{error\_13375}; and $\mathrm{UNfull} \ge 2/5$, \texttt{two\_fifths\_le\_UNfull}.
\item The range conditions of Table \ref{tab:ranges}, \texttt{conditions\_13375}, \texttt{params\_ok\_13375}, \texttt{cond19\_13375}, \texttt{cond25\_13375}, \texttt{display25\_first}, \texttt{display25\_third}, \texttt{lemma7\_range}, \texttt{remark1\_H} and \texttt{sieve\_ranges\_13375}; the remaining rows by the public script.
\item The assembly, \texttt{chenThreshold13375\_of\_}\allowbreak\texttt{deep\_closed} in \texttt{Cert1575Closed.lean}.
\end{itemize}

\textbf{Script values.} The $\alpha$ window and the cross checks $\varepsilon(1500) = 1/8349.3238$ and total $1.535054\cdot 10^{-4}$ come from the public script, run as \texttt{python3 scripts/i0088\_numerics.py}. The $u$ scan, the Table 1 row scan, the values for $A = 9$ and $8$, the margin $1/8331.07$ and the $\varepsilon$ sensitivity, the $U_N$ ratios of Appendix \ref{app:factor2}, the thresholds of Remark \ref{rem:constants} for other $C_1, C_2$, and the value $13.345$ from the table of \cite{BJS} come from a separate script that is not in the public repository. None of these enters a proof.

\textbf{Further notes.} Unused \texttt{sorry} statements remain in the import closure: \texttt{theorems567\_of\_inputs}, the superseded \texttt{Cert1567.eps1500\_cert}, and statements in \texttt{LeanLab/DERZ1997/Statements.lean} and \texttt{LeanLab/AlmostPrimeSums/Statements.lean}. None of the theorems named as proved uses them, as their axiom lists show. Version 2 of the registry entry, at commit \texttt{dda6b8b} of \url{https://github.com/sthubbar/goldbach-lean}, folder \path{entries/bordignonstarichkova2024grh}, also has the premises $0 \le C_1$ and $0 \le C_2$ in \texttt{Thm5J}, \texttt{Thm6J} and \texttt{Thm7J}; commit \texttt{2fdf0dc} does not have them, so the two statements differ in this respect. A qualitative Lean 4 formalization of Chen's theorem with a non-explicit threshold is claimed in the unrefereed repository \cite{Lean}. The preprint \cite{OG} reports in its Appendix D.2 that its proof was replayed in Lean; we have not built or examined that proof.

\textbf{Data availability.} The build command is \texttt{lake build LeanLab.BS2022GRH.Cert1575Closed Papers.ChenGRH13375}; the log \texttt{logs/paperB/20261028-public-repo-build-after-statement-fix.log} records a successful build at the public repository, with exit code $0$. Declarations carry the namespace prefix \texttt{LeanLab.BS2022GRH}. The README states exactly what the Lean proves and what it does not.

\appendix

\section{Derivation of $\mathrm{K3J}$ from \cite{BS-RJ}}\label{app:K3J}

Table \ref{tab:K3J_terms} records the assembly of $\mathrm{K3J}$ term by term, with signs.

\begin{table}[htbp]
\centering
\caption{$\mathrm{K3J}$ terms at $\alpha = 0.00256$, $\varepsilon = 1/8349$, $C_1 = 112$, $C_2 = 114$, $g = e^\gamma$.}
\label{tab:K3J_terms}
\footnotesize
\begin{tabular}{@{}p{0.10\textwidth}p{0.33\textwidth}p{0.25\textwidth}p{0.05\textwidth}p{0.12\textwidth}@{}}
\toprule
Term & Expression & Source in \cite{BS-RJ} & Sign & Value \\
\midrule
$T_5$ main & $8\cdot \frac{2g\log(3-8\alpha)}{4-8\alpha}$ & Theorem 5, p.\ 1228, inner bracket $f(s)$ at $s = 4-8\alpha$ & $+$ & $+7.818059$ \\
\addlinespace[3pt]
$T_5$ sieve & $8\cdot \varepsilon C_2\frac{3e^{8\alpha-2}}{4-8\alpha}$ & Theorem 5, p.\ 1228 & $-$ & $-0.011375$ \\
\addlinespace[3pt]
$T_6$ main & $\tfrac12\cdot 8(1+5\cdot 10^{-5})\frac{(g/4)(\log 6 + \log\frac{3-8\alpha}{3-18\alpha})}{1/2-\alpha}$ & Theorem 6, pp.\ 1231--1232, display $l_1$; factor $1+5\cdot 10^{-5}$ from Lemma 11, p.\ 1228 & $-$ & $-6.446572$ \\
\addlinespace[3pt]
$T_6$ sieve & $\tfrac12\cdot 8(1+5\cdot 10^{-5})\log(8/3)\,\varepsilon C_1$ & Theorem 6, display $l_1$ & $-$ & $-0.052633$ \\
\addlinespace[3pt]
$T_7$ main & $\tfrac12\cdot \frac{2g}{1/2-\alpha}\,\bar c$ & Theorem 7, pp.\ 1234--1235, with (29), p.\ 1237, and Lemma 14, p.\ 1237 & $-$ & $-1.300014$ \\
\addlinespace[3pt]
$T_7$ sieve & $\tfrac12\cdot 3\varepsilon C_1\,\bar c$ & Theorem 7, pp.\ 1234--1235, with (29), p.\ 1237, and Lemma 14, p.\ 1237 & $-$ & $-0.007306$ \\
\midrule
Sum & $\mathrm{K3J}$ & Weights $1, -1/2, -1/2$ from Lemma 9, p.\ 1227 & & $1.58626\cdot 10^{-4}$ \\
\bottomrule
\end{tabular}
\par\smallskip
{\footnotesize Values use $\bar c < 0.363084$; with the exact $\bar c$ the sum is $1.5960\cdot 10^{-4}$, as in Section 2.\par}
\end{table}

Each piece arises from \cite{BS-RJ} as follows:
\begin{itemize}
\item By Lemma 9 of \cite{BS-RJ}, p.\ 1227 (Chen's weighted inequality),
\begin{equation}\label{eq:app_lem9}
\pi_2(N) > S(\mathcal A,\mathbb P,z) - \tfrac12\sum_{z\le q<y} S(\mathcal A_q,\mathbb P,z) - \tfrac12 S(\mathcal B,\mathbb P,y) - 2N^{7/8} - N^{1/3},
\end{equation}
with $z = N^{1/8}$ and $y = N^{1/3}$ (Section 5, p.\ 1226). This gives the weights $1$, $-1/2$, and $-1/2$. For a prime $q \mid N$ the set $\mathcal A_q$ is empty, since $q \mid N-p$ would force $p = q$, while $\mathcal A$ uses only primes $p \nmid N$; so the sum may be restricted to $q \nmid N$, as in Theorem 6.
\item By Theorem 5 of \cite{BS-RJ}, p.\ 1228,
\begin{multline}\label{eq:app_thm5}
S(\mathcal A,\mathbb P,z) > 8\frac{U_N N}{\log^2 N}\Bigl(\Bigl(1-\frac{0.62\log X_2}{X_2^{1/16}}\Bigr) \\
\times\Bigl(\frac{2e^\gamma\log(3-8\alpha_1)}{4-8\alpha_1} - \varepsilon C_2(\varepsilon)\frac{3e^{8\alpha_1-2}}{4-8\alpha_1}\Bigr) - E_5\Bigr),
\end{multline}
where $E_5$ is a term of order $\log^{-8} N$. The factor $8$ comes from $V(z)$ and $\log z = \tfrac18\log N$ (Lemma 10), together with $|\mathcal A| \ge N/\log N$ (Lemma 11); the inner bracket is $f(s) - \varepsilon C_2 e^2 h(s)$ evaluated at $s = 4 - 8\alpha_1$, where $f(s) = 2e^\gamma\log(s-1)/s$ and $h(s) = 3s^{-1}e^{-s}$ (proof of Theorem 5, p.\ 1229).
\item By Theorem 6 of \cite{BS-RJ}, pp.\ 1231 to 1232,
\begin{equation}\label{eq:app_thm6}
\sum_{z\le q<y,\,q\nmid N} S(\mathcal A_q,\mathbb P,z) \le \frac{8U_N N}{\log^2 N}\bigl(l_1 + l_2/\log^{A-3}N + l_3/\log^{A-1}N\bigr)
\end{equation}
with
\begin{equation}\label{eq:app_l1}
\begin{aligned}
l_1 &= (1+5\cdot10^{-5})\Bigl(1+\frac{0.62\log X_2}{X_2^{1/16}}\Bigr)\frac{X_2^{1/8}}{X_2^{1/8}-1} \\
&\quad\times \Bigl(\frac{e^\gamma}{4}\Bigl(\frac{\log 6+\log\frac{3-8\alpha_2}{3-18\alpha_2}}{\frac12-\alpha_2} + \frac{512}{k_{\alpha_2}\log^2 X_2}\Bigr) \\
&\qquad + \Bigl(\log\frac83 + \frac{64}{\log^2 X_2}\Bigr)\varepsilon C_1(\varepsilon)e^2h(k_{\alpha_2})\Bigr).
\end{aligned}
\end{equation}
The factor $1+5\cdot10^{-5}$ is the upper bound $|\mathcal A| \le (1+5\cdot10^{-5})N/\log N$ of Lemma 11, p.\ 1228. Since $k_{\alpha_2} = 8(1/6-\alpha_2) \in [1,2]$, we have $h(k_{\alpha_2}) = e^{-2}$ and $e^2h(k_{\alpha_2}) = 1$.
\item By Theorem 7 of \cite{BS-RJ}, pp.\ 1234 to 1235, and (29), p.\ 1237, the leading part of the upper bound for $S(\mathcal B,\mathbb P,y)$ is
\begin{equation}\label{eq:app_thm7}
\frac{U_N N}{\log^2 N}\Bigl(\frac{2e^\gamma}{\frac12-\alpha_3} + 3\varepsilon C_1(\varepsilon)\Bigr)\,\bar c\cdot(\text{li factor})\cdot(1+\varepsilon_1)\cdots,
\end{equation}
where $3\bigl(F(s) + \varepsilon C_1(\varepsilon)e^2h(s)\bigr)$, with $F(s) = 2e^\gamma/s$ and $h(s) = e^{-2}$ at $s = 3/2 - 3\alpha_3 \in [1,2]$, and $V(y) < 3U_N/\log N$ give the bracket, and $\bar c$ enters through Lemma 14.
\end{itemize}
Setting $\alpha_1 = \alpha_2 = \alpha_3 = \alpha$, dropping the factors listed in Appendix \ref{app:errors}, and collecting coefficients gives \eqref{eq:K3J}. Taking the $\alpha_i$ equal is optimal since the total decreases in each $\alpha_i$ and each $\alpha_i$ has its own copy of the binding condition.

\textbf{The full brackets.} Write $g = e^\gamma$, $\lambda_\pm = 1 \pm 0.62\log X_2/X_2^{1/16}$, $Y = X_2^{1/3}$, $k = 8(1/6-\alpha)$, and $T = \bigl(e^{-\gamma}\prod_{p>2}(1-(p-1)^{-2})\bigr)^{-1}$, the constant printed in Theorems 5, 6, 7, with $c_G$ of Lemma 13, p.\ 1230. The brackets of Theorems 5, 6, 7, in the normalisation of Appendix \ref{app:factor2}, are
\begin{align*}
B_5 &= \lambda_-\Bigl(\frac{2g\log(3-8\alpha)}{4-8\alpha} - \varepsilon C_2\frac{3e^{8\alpha-2}}{4-8\alpha}\Bigr) - \frac{T\,c_G(X_2)}{8\lambda_-\log^{A-2}N},\\
B_6 &= l_1 + \frac{l_2}{\log^{A-3}N} + \frac{l_3}{\log^{A-1}N},\\
l_2 &= \frac{c_G(X_2)}{8}\Bigl(0.50007 + \frac{1}{\log X_2}\Bigr)T,\\
l_3 &= \lambda_+\Bigl(\frac{2g}{k} + \varepsilon C_1 e^2 h(k)\Bigr)c_G(X_2),
\end{align*}
with $l_1$ as in \eqref{eq:app_l1}, and
\begin{multline*}
B_7 = \Bigl(1+\frac{0.06\log X_2}{X_2^{1/6}}\Bigr)\Bigl(\frac{2g}{\frac12-\alpha}+3\varepsilon C_1\Bigr)(1+\varepsilon_1)\\
\times\frac{\log Y\,\bigl(\mathrm{li}(Y)+\sqrt Y\log Y/(8\pi)\bigr)}{Y}\,\Bigl(\bar c + \frac{36}{\log^2 X_2}\\
+ \Bigl(\log\frac83 + \frac{64}{\log^2 X_2}\Bigr)\Bigl(\frac{\log\sqrt{1+\varepsilon_1}}{\log^2 Y - \log^2\sqrt{1+\varepsilon_1}} + \frac{27}{\log^2 X_2}\Bigr)\Bigr)\\
+ \frac{T(1+\varepsilon_1)}{\log(1+\varepsilon_1)\log^{A-4}X_2}\Bigl(\frac{0.053\,\bar m(X_2,A,X_2^{1/8})}{(1+\varepsilon_1)^{1/2}} + \frac{0.08\log^{A+1}X_2}{X_2^{1/8}}\Bigr).
\end{multline*}

\section{The factor $2$ in $U_N$}\label{app:factor2}

\textbf{Normalisation used.} We read Theorems 5, 6, 7 with $\mathrm{UNfull} := 2e^{-\gamma}\prod_{p>2}\bigl(1-(p-1)^{-2}\bigr)\prod_{p>2,\,p\mid N}\frac{p-1}{p-2}$, twice the printed $U_N$ of pp.\ 1214 and 1227 of \cite{BS-RJ}, as in (H2); Theorem 4 does not involve $U_N$, and the theorem holds under either reading. The conclusion of Theorem \ref{thm:main} does not mention $U_N$, and $\mathrm{K3J}$ is a constant independent of $U_N$. Here $U_N$ enters only as a common positive factor: Theorems 5, 6, 7 give bounds $8B_5$, $8B_6$ and $B_7$ times $U_N N/\log^2 N$, so with the Lemma 9 weights the combination $8B_5 - 4B_6 - \tfrac12 B_7$ multiplies the same $U_N$, and its sign, governed by $\mathrm{K3J}$, does not depend on which normalisation is used, provided Theorems 5, 6, 7 are read in the same one. The last step needs a lower bound on $U_N$ to beat $\sqrt N + 1$ and the error terms: $U_N \ge 0.37$ in the printed normalisation, Appendix \ref{app:errors}, and $\mathrm{UNfull} \ge 2/5$ in the doubled one; both suffice at $\log\log N \ge 13.375$ with a wide margin. Hence the threshold $13.375$ is the same under either consistent reading.

Pages 1214 and 1227 of \cite{BS-RJ} print $U_N = e^{-\gamma}\prod_{p>2}\bigl(1 - \frac{1}{(p-1)^2}\bigr)\prod_{p>2,\,p\mid N}\frac{p-1}{p-2}$. This is half the limit of $V(x)\log x$ in Lemma 10, as shown below. The companion paper \cite{BJS}, arXiv:2207.09452, defines $U_N$ with $2e^{-\gamma}$. We trace the factor $2$ line by line through the five results used in Section 5.4:
\begin{itemize}
\item \textbf{Lemma 10} (p.\ 1227). Lemma 10 states that $V(x) = \prod_{p<x,\,p\nmid N}\bigl(1 - \frac{1}{p-1}\bigr)$ is asymptotic to $U_N/\log x$. Since $N$ is even, $p = 2$ is absent from $V(x)$; using $1 - \frac{1}{p-1} = \bigl(1 - \frac{1}{p}\bigr)\bigl(1 - \frac{1}{(p-1)^2}\bigr)$ and Mertens' theorem, dropping the $p = 2$ factor $1 - 1/2$ doubles the product, so $V(x)\log x$ tends to $\mathrm{UNfull}$, twice the printed $U_N$ (numerically, by a separate script, for primes below $10^8$, $V(x)\log x$ divided by the printed $U_N$ is $1.99756$, $1.99992$, and $1.999992$ at $x = 10^4, 10^6, 10^8$ for $N = 2^{20}$, $9699690$, and $10^{12}+2$ alike).
\item \textbf{Theorem 5} (p.\ 1228). Through Theorem 5 the factor $8$ comes from $V(z)$ with $\log z = \tfrac18\log N$, and the corrected $V(z)$ carries the factor $2$ into the lower bound with $\mathrm{UNfull}$. The printed $(e^{-\gamma}\prod_{p>2}(1-(p-1)^{-2}))^{-1}$ in the error terms is twice the needed inverse and only weakens them.
\item \textbf{Theorem 6} (pp.\ 1231--1232) and \textbf{Theorem 7} (pp.\ 1234--1235). For both upper bounds, the proofs give the bounds with $\mathrm{UNfull}$, and the printed $(e^{-\gamma}\prod_{p>2}(1-(p-1)^{-2}))^{-1}$ in their error terms is twice the needed inverse and only weakens them.
\item \textbf{Lemma 9} (p.\ 1227). Through Lemma 9 nothing changes, because Lemma 9 has no $U_N$.
\end{itemize}
We make no claim that Theorem 3 of \cite{BS-RJ} is wrong: with $\mathrm{UNfull}$ it holds as a coefficient statement.

\section{Omitted terms and error terms}\label{app:errors}

Table \ref{tab:errors} summarizes the terms omitted from $\mathrm{K3J}$ and the error terms at $\log X_2 = 643707.69$.

\begin{table}[htbp]
\centering
\caption{Omitted factors and error terms at $\log X_2 = 643707.69$, measured against $U_N N/\log^2 N$.}
\label{tab:errors}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Term & Source in \cite{BS-RJ} & Size against $U_N N/\log^2 N$ \\
\midrule
$\mathrm{li}$ factor $\frac{\log y\,(\mathrm{li}(y)+\sqrt{y}\log y/(8\pi))}{y}$ & Theorem 7, Lemma 14 & relative $1/\log y = 4.66\cdot 10^{-6}$, absolute about $6\cdot 10^{-6}$; largest omitted term, included in the total $1.535054\cdot 10^{-4}$ \\
\addlinespace[3pt]
$512/(k\log^2 X_2)$ and $64/\log^2 X_2$ in $l_1$; $36/\log^2 X_2$ and $27/\log^2 X_2$ in Theorem 7 & Theorems 6 and 7 & at most $10^{-9}$; included in the total $1.535054\cdot 10^{-4}$ \\
\addlinespace[3pt]
$(1 \pm 0.62\log X_2/X_2^{1/16})$, $X_2^{1/8}/(X_2^{1/8}-1)$, $(1+0.06\log X_2/X_2^{1/6})$, $1+\varepsilon_1$ & Theorems 5 to 7 & relative $e^{-40000}$ or $10^{-20}$ \\
\addlinespace[3pt]
$E_5$, $l_2/\log^{7} N$, and $l_3/\log^{9} N$ & Theorems 5 and 6 & below $10^{-40}$ \\
\addlinespace[3pt]
Remainder of (33) & Section 5.4, p.\ 1241 & $< 1.7\cdot 10^{-15}$ \\
\addlinespace[3pt]
$2N^{7/8} + N^{1/3} + \sqrt{N} + 1$ & Lemma 9, Corollary 1 & ratio to $9\cdot 10^{-5}U_N N/\log^2 N$ is $\le 6.01\cdot 10^4\log^2 N\cdot N^{-1/8} < e^{-80425}$ \\
\bottomrule
\end{tabular}
\end{table}

The bounds in the last two rows of Table \ref{tab:errors} are obtained as follows:
\begin{itemize}
\item From the definition of $U_N$ in Theorem 3 and Lemma 10 of \cite{BS-RJ},
\[
U_N \ge e^{-\gamma}\prod_{p>2}\bigl(1-(p-1)^{-2}\bigr) = 0.5614594836\cdot 0.66016181 \ge 0.370654 > 0.37,
\]
since the product over $p \mid N$ is at least $1$.
\item The journal defines $\bar m$ in (31), pp.\ 1239 to 1240, and bounds $M_\varphi(D^*) \le 1.08$ on p.\ 1240; the bound
\[
\bar m(N,10,N^{1/8}) \le 2\cdot 1.08\,\bigl(2/\log 2 + 4e^{-13000}\bigr) < 6.2325 \le 8
\]
is ours: every other term of (31) carries $\log^{11} N$ or $\log^{12} N$ times a negative power of $w = N^{1/8}$, below $e^{-13000}$. Consequently, the remainder of (33), p.\ 1241, where the constant $0.053$ is printed in (33), satisfies
\begin{multline*}
\frac{1+\varepsilon_1}{U_N\log(1+\varepsilon_1)\log^{6}N}\bigl[0.053\,\bar m(1+\varepsilon_1)^{-1/2} + 0.08N^{-1/8}\log^{11}N\bigr] \\
\le 1.0001\cdot\frac{0.053\cdot 8\cdot 10^{20}}{0.37\cdot 7.1\cdot 10^{34}} < 1.7\cdot 10^{-15}.
\end{multline*}
\item From Lemma 9 and Corollary 1, comparing $2N^{7/8} + N^{1/3} + \sqrt N + 1$ against $9\cdot10^{-5}U_N N/\log^2 N$ with $U_N \ge 0.37$ gives a ratio bounded by
\[
\frac{2 + N^{-13/24} + N^{-3/8} + N^{-7/8}}{3.33\cdot10^{-5}}\log^2 N\cdot N^{-1/8} \le 6.01\cdot10^4\log^2 N\cdot N^{-1/8},
\]
whose logarithm at $\log N = 643707.69$ is $11.0 + 26.75 - 80463.46 < -80425$, and $2\log t - t/8$ decreases for $t > 16$.
\end{itemize}

\section{The value of $\varepsilon(1500)$}\label{app:eps}

By display (6) of \cite{BS-RJ}, p.\ 1221,
\begin{equation}\label{eq:eps_def}
\varepsilon(u_0) = \exp\Bigl(1.131\cdot10^{-7} + \Bigl(\frac{u_0}{u_0-2}+0.501\Bigr)\sum_{p\ge u_0}p^{-2}\Bigr) - 1.
\end{equation}
We sum $p^{-2}$ over primes $1500 \le p < 10^9$ with a segmented sieve in the public script of Section \ref{sec:verification}, giving $7.96425\cdot10^{-5}$, and bound the tail using $\pi(t) < 1.25506\,t/\log t$, \cite[Corollary 1, (3.6)]{RS}, and partial summation:
\begin{align*}
\sum_{p \ge X} p^{-2} &= \int_X^\infty t^{-2}\,d\pi(t) \le \int_X^\infty 2\pi(t)\,t^{-3}\,dt \\
&\le 2\cdot 1.25506 \int_X^\infty \frac{dt}{t^2 \log t} \le \frac{2\cdot 1.25506}{X \log X},
\end{align*}
the boundary term $-\pi(X)/X^2$ being negative; at $X = 10^9$ this is $1.2113\cdot 10^{-10}$. Hence
\[
\varepsilon(1500) = 1.1977018\cdot10^{-4} = 1/8349.3238 < 1/8349,
\]
with a margin of $4.6\cdot10^{-9}$. The same method gives $\varepsilon(1000) = 1/5235.667 < 1/5235$, matching \cite{BS-RJ}.

The conclusion is not sensitive to this margin: at $\alpha = 0.00256$ and $\log\log X_2 = 13.375$ the total stays positive for every $\varepsilon < 1/8331.07$, and the $6100$ row of Table 1 needs only $\varepsilon < 1/6100$. At $u = 1500$ with the row $6100$, the values $1/\varepsilon = 8340$, $8300$, $8000$, $7000$, $6100$ give totals $7.6548\cdot 10^{-5}$, $-2.6751\cdot 10^{-4}$, $-2.9576\cdot 10^{-3}$, $-1.3590\cdot 10^{-2}$, $-2.6139\cdot 10^{-2}$ at $\alpha = 0.00256$ and $13.375$, and best thresholds $13.37357$, $13.37789$, $13.41228$, $13.56120$, $13.77160$; the threshold $13.375$ needs $1/\varepsilon(1500)$ above $8331.07$, and the computed value is $8349.3238$.

The script numbers in this note use mpmath at $30$ digits with a double precision prime sum and take about $8$ s on a $2$ core PC; they are cross checks only and enter no proof. Table 1 of \cite{BS-RJ} is used as printed, and we claim nothing beyond the source about the rigour of its computation.

\section*{Acknowledgement}

The author thanks M.\ Bordignon and V.\ Starichkova for their paper \cite{BS-RJ}, whose method this note uses unchanged.

\section*{Contributions}

Steve Hubbard designed the research program and directed this work. AI tools, Claude and Gemini, were used to write the Lean code and draft the text. The author takes full responsibility for the content.


\begin{thebibliography}{99}

\bibitem{BS-RJ}
M.~Bordignon and V.~Starichkova,
\emph{An explicit version of Chen's theorem assuming the Generalized Riemann Hypothesis},
Ramanujan J.\ \textbf{64} (2024), no.~4, 1213--1242,
\url{https://doi.org/10.1007/s11139-024-00866-x}.

\bibitem{BS-arXiv}
M.~Bordignon and V.~Starichkova,
\emph{An explicit version of Chen's theorem assuming the Generalized Riemann Hypothesis},
arXiv:2211.08844, v1, 2022.

\bibitem{BJS}
M.~Bordignon, D.~R.~Johnston and V.~Starichkova,
\emph{An explicit version of Chen's theorem and the linear sieve},
Int.\ J.\ Number Theory \textbf{21} (2025), 2497--2572,
\url{https://doi.org/10.1142/S1793042125501192}; arXiv:2207.09452.

\bibitem{Chen}
J.~R.~Chen,
\emph{On the representation of a larger even integer as the sum of a prime and the product of at most two primes},
Sci.\ Sinica \textbf{16} (1973), 157--176.

\bibitem{JS}
D.~R.~Johnston and V.~V.~Starichkova,
\emph{Some explicit results on the sum of a prime and an almost prime},
Acta Math.\ Hungar.\ \textbf{177} (2025), 163--192,
\url{https://doi.org/10.1007/s10474-025-01572-w}; arXiv:2208.01229.

\bibitem{Lean}
subfish-zhou,
\emph{goldbach-lean},
\url{https://github.com/subfish-zhou/goldbach-lean}.

\bibitem{LS}
N.~Z.~Li and Z.~Shen,
\emph{The global $1+2$ Goldbach conjecture},
arXiv:2612.02559, v2, 2026; first version, with the Our Proof Project, Zenodo, 27 November 2026,
\url{https://doi.org/10.5281/zenodo.24603388}.

\bibitem{Liu}
Y.~Liu,
\emph{Chen's theorem for every even integer under GRH},
Hexagon preprint 2612.00047, v1, 2026,
\url{https://hexagonmath.org/2612.00047v1}.

\bibitem{OSHP}
T.~Oliveira e Silva, S.~Herzog and S.~Pardi,
\emph{Empirical verification of the even Goldbach conjecture and computation of prime gaps up to $4\cdot 10^{18}$},
Math.\ Comp.\ \textbf{83} (2014), no.~288, 2033--2060.

\bibitem{OG}
Our Goldbach,
\emph{Massively collaborative mathematics in the AI era: open communities as a path to the frontier},
arXiv:2612.38135, v1, 2026.

\bibitem{RS}
J.~B.~Rosser and L.~Schoenfeld,
\emph{Approximate formulas for some functions of prime numbers},
Illinois J.\ Math.\ \textbf{6} (1962), 64--94.

\bibitem{Yamada}
T.~Yamada,
\emph{Explicit Chen's theorem},
arXiv:1511.03409, 2015.

\end{thebibliography}
\end{document}